\documentclass[12pt]{article}
\usepackage[letterpaper,textwidth=5.84in,textheight=8.12in,top=1.38in,headheight=16pt,headsep=22pt,footskip=32pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,xcolor}
\definecolor{ink}{HTML}{18314B}
\definecolor{accent}{HTML}{185478}
\usepackage[linkcolor=accent,citecolor=accent,urlcolor=accent,colorlinks=true]{hyperref}
\hypersetup{pdftitle={Forcing fixed points},pdfauthor={Jaden Wong},pdfsubject={Deletion budgets in the cycle notation of a derangement}}
\newtheorem{thm}{Theorem}[section]

\newtheorem{prop}[thm]{Proposition}

\theoremstyle{definition}

\newcommand{\lead}[1]{\par\medskip\noindent\textcolor{accent}{\textbf{#1}}\enspace}

\newcommand{\floor}[1]{\left\lfloor#1\right\rfloor}

\renewcommand{\arraystretch}{1.1}
\selectfont
\begin{document}
\thispagestyle{plain}
\noindent{\color{accent}\small\scshape Permutation statistics}\par
\vspace{.8em}
\noindent{\color{ink}\huge\bfseries Forcing fixed points\par}
\vspace{.55em}
\noindent{\Large Deletion budgets in the cycle notation of a derangement\par}
\vspace{.9em}
\noindent Contributed by Jaden Wong \hfill {\small MSC 2020 \enspace 05A05}\par
\vspace{.6em}
{\color{accent}\hrule height 1pt}

\begin{abstract}
Delete symbols from the cycles of a uniform derangement and reconnect each remaining cycle in its original order. What is the least number of deletions that creates at least $r$ fixed points? We count the optimal deletion sets, compute the exact budget distribution including infeasibility and derive the tail of the fixed-target limiting law. The sum of the first $r$ cycle costs and its largest term have asymptotically equal tail probabilities, although the limiting cost has infinite mean.
\end{abstract}
\section{Deleting a symbol}
Consider $(1\,4)(2\,6\,3)(5\,8\,7\,9)$. Deleting 4 leaves 1 fixed. To obtain two fixed points one may additionally delete 6 and 3. Removing both symbols from the first cycle would simply erase that cycle. In general we strike the selected symbols from each cycle, keep the others in cyclic order and discard empty cycles. All symbols to be removed are chosen with knowledge of the permutation.

A derangement has no fixed points. Let its cycle lengths in increasing order with ties retained be $L_1,\ldots,L_K$. Write $B_r$ for the least size of a deletion set leaving at least $r$ fixed points. Set $B_0=0$ and use infinity for an impossible target.

\begin{prop}
For $1\le r\le K$,
\[
 B_r=\sum_{i=1}^r (L_i-1).
\]
If $L_r=j$, $a$ cycles are shorter than $j$ and $b$ have length $j$, the number of minimum deletion sets is
\[
 \left(\prod_{i=1}^a L_i\right)\binom b{r-a}j^{r-a}.
\]
For $r>K$ the target is impossible.
\end{prop}
\begin{proof}
A cycle of length $s$ gives a fixed point only by losing exactly $s-1$ symbols and can never give two. Every cost is positive. An optimal set therefore creates precisely $r$ fixed points and touches no other cycle. Exchanging a chosen longer cycle for an unchosen shorter one strictly saves deletions. The ties at the last chosen length are the only freedom in the selected cycles. Each selected cycle permits any one of its symbols to survive, independently.
\end{proof}
In the opening example six sets achieve the two-point minimum. If the last cycle also had length three the number would double. The cost would stay unchanged.

\section{An integer law with missing mass}
Let $A(n,j,r;t)$ count permutations of $n$ specified labels having all cycle lengths at least $j$, for which $B_r=t$ is finite. We take $j\ge2$. The empty permutation contributes once for $r=t=0$ and otherwise contributes zero. If $n>0$ and $n<j\max(1,r)$ every entry vanishes. The recursion below omits the probability of failure until normalization.

\begin{thm}
With $m=n-bj$ and $u=\min(b,r)$ in the summand,
\[
 A(n,j,r;t)=
 \sum_{b=0}^{\floor{n/j}}
 \frac{n!}{m!\,j^b b!}
 A(m,j+1,r-u;t-u(j-1))
\]
for $n>0$, with negative budgets assigned zero.
\end{thm}
\begin{proof}
Choose the $bj$ symbols in cycles of length exactly $j$, order them and split them into successive groups of length $j$. Divide by $j$ for the rotation of each group and by $b!$ for the order of the groups. The residual permutation uses lengths at least $j+1$. The first $u$ selected cycles have cost $j-1$ each. There is no factor choosing among the tied cycles here because we count permutations once irrespective of their number of optimal deletion sets.
\end{proof}

Set $D_n=A(n,2,0;0)$. For a uniform derangement on $n\ge2$ labels the probability of feasibility is $\sum_t A(n,2,r;t)/D_n$. Conditional quantiles divide by the numerator of this fraction. For instance at $n=10$ and $r=2$, feasibility has probability about $0.728172$. Conditional on feasibility the median cost is eight. This is the entire cost of shrinking a permutation with two cycles to two singleton cycles. A low budget of two succeeds only when there are at least two transpositions.

\section{The limit at a fixed target}
The independent Poisson description of short cycles in random permutations is classical, as in Arratia and Tavar\'e \cite{at}. We give the conditioning argument to specify the limiting variables precisely. Let $Z_j$, $j\ge2$, be independent Poisson variables of means $1/j$. Make a list containing $Z_j$ copies of the cost $j-1$, in increasing order. Write $V_i$ for its $i$th entry and $S_r$ for the sum of its first $r$ entries.

For $b\ge2$ and specified nonnegative cycle counts $c_2,\ldots,c_b$ put $v=\sum_{j=2}^b jc_j$. Under an unrestricted uniform permutation the probability of these counts and no fixed points is
\[
 \prod_{j=2}^b\frac{1}{j^{c_j}c_j!}
 [z^{n-v}]\frac{\exp(-\sum_{j=1}^b z^j/j)}{1-z}.
\]
Indeed the cycle ordering argument in the recursion supplies the factors and the remaining lengths contribute $\exp(\sum_{j>b}z^j/j)$. The coefficient is a partial sum of the Taylor coefficients of an entire function, tending to $\exp(-\sum_{j=1}^b1/j)$. Dividing by $D_n/n!\to e^{-1}$ gives the joint Poisson probabilities. The denominator limit also follows by taking $b=1$.

The number of entries of cost at most $x$ is Poisson with mean
\[
 \mu(x)=\sum_{j=2}^{\floor x+1}1/j .
\]
This diverges, so every fixed entry exists almost surely. For integer $x\ge0$ the event $B_r\le x$ uses only cycle lengths at most $x+1$, and the same finite test defines $S_r\le x$. The limiting probabilities therefore agree. In particular infeasibility tends to zero by first taking $n$ large and then $x$ large. Conditional on feasibility the same limiting law holds.

\section{One term controls the tail}
\begin{thm}
For fixed positive $r$ and Euler's constant $\gamma$,
\[
 \Pr(S_r>x)\sim\Pr(V_r>x)\sim
 \frac{e^{1-\gamma}}{(r-1)!}\frac{(\log x)^{r-1}}{x}.
\]
\end{thm}
\begin{proof}
The second probability equals $e^{-\mu(x)}\sum_{i=0}^{r-1}\mu(x)^i/i!$. Use $\mu(x)=\log x+\gamma-1+o(1)$. For $r=1$ this suffices. For $r\ge2$ fix $0<\epsilon<1$. If $S_r>x$ and $V_r\le(1-\epsilon)x$, then $V_{r-1}>\epsilon x/(r-1)$. Thus
\[
 \Pr(V_r>x)\le\Pr(S_r>x)
 \le\Pr(V_r>(1-\epsilon)x)+
 \Pr(V_{r-1}>\epsilon x/(r-1)).
\]
After division by $\Pr(V_r>x)$ the last term tends to zero because it loses one power of the logarithm. The other upper term tends to $1/(1-\epsilon)$. Let $\epsilon$ decrease to zero.
\end{proof}
Summing the tail gives infinite mean. The finite conditional means must diverge as well, by applying convergence to each bounded truncation and then increasing the truncation level. This argument gives no rate in $n$. In contrast the minimum budget success probability tends to $\Pr(Z_2\ge r)$, a positive constant for each fixed target.

\lead{Verification and tables.}
The Python program compares the recursion through order eight and targets zero through four with explicit deletion masks on every derangement. It follows each surviving symbol to the next surviving one to test fixation. For the larger orders it checks $D_n$ by inclusion and exclusion. Quantiles are the first integer reaching the indicated cumulative probability. Lean 4.19.0 checked the cycle cost, exchange arithmetic and remaining quota twice. The distribution and limits are outside Lean. OpenAI Codex generated the paper and code under the direction of contributor Jaden Wong. No human review is claimed.

\clearpage\subsection*{Target 2, orders 10 through 35}
The first probabilities use every derangement. Quantiles and mean are conditional on feasibility. The minimum budget column uses exactly $r$ deletions as a cap.
\begin{center}\renewcommand{\arraystretch}{0.94}\small\setlength{\tabcolsep}{5pt}\begin{tabular}{rrrrrr}\toprule
$n$&feasible&min. budget&median&90th&mean\\\midrule
10&0.728172&0.090373&8&8&6.1925\\
11&0.752883&0.090542&9&9&6.6872\\
12&0.773477&0.090157&10&10&7.1604\\
13&0.790901&0.090179&11&11&7.5953\\
14&0.805837&0.090210&12&12&8.0190\\
15&0.818781&0.090205&7&13&8.4149\\
16&0.830107&0.090204&7&14&8.7976\\
17&0.840101&0.090204&7&15&9.1605\\
18&0.848984&0.090204&8&16&9.5118\\
19&0.856933&0.090204&8&17&9.8460\\
20&0.864086&0.090204&8&18&10.1719\\
21&0.870558&0.090204&8&19&10.4830\\
22&0.876442&0.090204&8&20&10.7859\\
23&0.881814&0.090204&8&21&11.0774\\
24&0.886738&0.090204&8&22&11.3616\\
25&0.891269&0.090204&8&23&11.6353\\
26&0.895451&0.090204&8&24&11.9032\\
27&0.899323&0.090204&8&25&12.1619\\
28&0.902919&0.090204&9&26&12.4150\\
29&0.906266&0.090204&9&27&12.6604\\
30&0.909391&0.090204&9&28&12.9007\\
31&0.912313&0.090204&9&29&13.1340\\
32&0.915054&0.090204&9&30&13.3630\\
33&0.917628&0.090204&9&31&13.5856\\
34&0.920051&0.090204&9&32&13.8040\\
35&0.922335&0.090204&9&33&14.0170\\
\bottomrule\end{tabular}\end{center}
\lead{Exact endpoint.} At $n=35$ the number of feasible derangements is\par\smallskip{\raggedright\scriptsize\ttfamily 3506119900\allowbreak 3763565227\allowbreak 7043930430\allowbreak 9358940514}.
\clearpage\subsection*{Target 2, orders 36 through 61}
The first probabilities use every derangement. Quantiles and mean are conditional on feasibility. The minimum budget column uses exactly $r$ deletions as a cap.
\begin{center}\renewcommand{\arraystretch}{0.94}\small\setlength{\tabcolsep}{5pt}\begin{tabular}{rrrrrr}\toprule
$n$&feasible&min. budget&median&90th&mean\\\midrule
36&0.924492&0.090204&9&34&14.2262\\
37&0.926533&0.090204&9&35&14.4302\\
38&0.928466&0.090204&9&36&14.6310\\
39&0.930300&0.090204&9&37&14.8270\\
40&0.932043&0.090204&9&38&15.0199\\
41&0.933700&0.090204&9&39&15.2086\\
42&0.935279&0.090204&9&40&15.3944\\
43&0.936784&0.090204&9&41&15.5762\\
44&0.938221&0.090204&9&42&15.7555\\
45&0.939594&0.090204&9&43&15.9311\\
46&0.940907&0.090204&9&44&16.1041\\
47&0.942164&0.090204&9&45&16.2740\\
48&0.943369&0.090204&9&46&16.4414\\
49&0.944525&0.090204&9&47&16.6058\\
50&0.945634&0.090204&9&48&16.7680\\
51&0.946700&0.090204&9&49&16.9273\\
52&0.947725&0.090204&9&50&17.0846\\
53&0.948712&0.090204&9&51&17.2393\\
54&0.949661&0.090204&9&52&17.3919\\
55&0.950577&0.090204&9&53&17.5421\\
56&0.951459&0.090204&9&54&17.6905\\
57&0.952311&0.090204&9&55&17.8366\\
58&0.953133&0.090204&9&56&17.9809\\
59&0.953927&0.090204&9&57&18.1230\\
60&0.954695&0.090204&9&58&18.2635\\
61&0.955438&0.090204&9&59&18.4020\\
\bottomrule\end{tabular}\end{center}
\lead{Exact endpoint.} At $n=61$ the number of feasible derangements is\par\smallskip{\raggedright\scriptsize\ttfamily 1784073383\allowbreak 1809324173\allowbreak 2984244374\allowbreak 0579970961\allowbreak 9282990784\allowbreak 9211922047\allowbreak 5512317009\allowbreak 2864265453\allowbreak 8420}.
\clearpage\subsection*{Target 3, orders 10 through 35}
The first probabilities use every derangement. Quantiles and mean are conditional on feasibility. The minimum budget column uses exactly $r$ deletions as a cap.
\begin{center}\renewcommand{\arraystretch}{0.94}\small\setlength{\tabcolsep}{5pt}\begin{tabular}{rrrrrr}\toprule
$n$&feasible&min. budget&median&90th&mean\\\midrule
10&0.261210&0.014866&7&7&6.5556\\
11&0.300915&0.013686&8&8&7.3126\\
12&0.336520&0.014413&9&9&8.0434\\
13&0.368548&0.014461&10&10&8.7493\\
14&0.397471&0.014378&11&11&9.4325\\
15&0.423700&0.014382&12&12&10.0885\\
16&0.447584&0.014389&13&13&10.7287\\
17&0.469419&0.014388&14&14&11.3489\\
18&0.489457&0.014388&15&15&11.9533\\
19&0.507912&0.014388&16&16&12.5413\\
20&0.524966&0.014388&17&17&13.1154\\
21&0.540774&0.014388&18&18&13.6750\\
22&0.555470&0.014388&19&19&14.2233\\
23&0.569169&0.014388&20&20&14.7587\\
24&0.581972&0.014388&21&21&15.2832\\
25&0.593966&0.014388&22&22&15.7970\\
26&0.605226&0.014388&23&23&16.3011\\
27&0.615820&0.014388&24&24&16.7951\\
28&0.625807&0.014388&25&25&17.2805\\
29&0.635239&0.014388&26&26&17.7570\\
30&0.644161&0.014388&17&27&18.2255\\
31&0.652616&0.014388&17&28&18.6860\\
32&0.660641&0.014388&18&29&19.1391\\
33&0.668267&0.014388&18&30&19.5848\\
34&0.675525&0.014388&18&31&20.0239\\
35&0.682443&0.014388&18&32&20.4561\\
\bottomrule\end{tabular}\end{center}
\lead{Exact endpoint.} At $n=35$ the number of feasible derangements is\par\smallskip{\raggedright\scriptsize\ttfamily 2594205354\allowbreak 5227060114\allowbreak 8536649273\allowbreak 2834140514}.
\clearpage\subsection*{Target 3, orders 36 through 61}
The first probabilities use every derangement. Quantiles and mean are conditional on feasibility. The minimum budget column uses exactly $r$ deletions as a cap.
\begin{center}\renewcommand{\arraystretch}{0.94}\small\setlength{\tabcolsep}{5pt}\begin{tabular}{rrrrrr}\toprule
$n$&feasible&min. budget&median&90th&mean\\\midrule
36&0.689043&0.014388&18&33&20.8821\\
37&0.695348&0.014388&19&34&21.3018\\
38&0.701378&0.014388&19&35&21.7158\\
39&0.707151&0.014388&19&36&22.1239\\
40&0.712684&0.014388&19&37&22.5267\\
41&0.717992&0.014388&20&38&22.9241\\
42&0.723088&0.014388&20&39&23.3165\\
43&0.727986&0.014388&20&40&23.7038\\
44&0.732698&0.014388&20&41&24.0864\\
45&0.737233&0.014388&21&42&24.4642\\
46&0.741602&0.014388&21&43&24.8377\\
47&0.745815&0.014388&21&44&25.2067\\
48&0.749879&0.014388&21&45&25.5715\\
49&0.753803&0.014388&21&46&25.9321\\
50&0.757595&0.014388&21&47&26.2889\\
51&0.761260&0.014388&22&48&26.6416\\
52&0.764806&0.014388&22&49&26.9907\\
53&0.768238&0.014388&22&50&27.3360\\
54&0.771561&0.014388&22&51&27.6778\\
55&0.774782&0.014388&22&52&28.0161\\
56&0.777905&0.014388&22&53&28.3510\\
57&0.780935&0.014388&22&54&28.6825\\
58&0.783875&0.014388&23&55&29.0109\\
59&0.786729&0.014388&23&56&29.3361\\
60&0.789503&0.014388&23&57&29.6582\\
61&0.792198&0.014388&23&58&29.9773\\
\bottomrule\end{tabular}\end{center}
\lead{Exact endpoint.} At $n=61$ the number of feasible derangements is\par\smallskip{\raggedright\scriptsize\ttfamily 1479258671\allowbreak 5390918365\allowbreak 7514248892\allowbreak 2524539203\allowbreak 1933862372\allowbreak 5253174259\allowbreak 1455987752\allowbreak 3264265453\allowbreak 8420}.
\clearpage\subsection*{Target 4, orders 10 through 35}
The first probabilities use every derangement. Quantiles and mean are conditional on feasibility. The minimum budget column uses exactly $r$ deletions as a cap.
\begin{center}\renewcommand{\arraystretch}{0.94}\small\setlength{\tabcolsep}{5pt}\begin{tabular}{rrrrrr}\toprule
$n$&feasible&min. budget&median&90th&mean\\\midrule
10&0.033743&0.000708&6&6&5.9580\\
11&0.050391&0.002360&7&7&6.8595\\
12&0.067959&0.001829&8&8&7.7535\\
13&0.085879&0.001652&9&9&8.6108\\
14&0.103782&0.001754&10&10&9.4464\\
15&0.121433&0.001762&11&11&10.2657\\
16&0.138685&0.001750&12&12&11.0683\\
17&0.155451&0.001751&13&13&11.8521\\
18&0.171680&0.001752&14&14&12.6220\\
19&0.187351&0.001752&15&15&13.3780\\
20&0.202456&0.001752&16&16&14.1214\\
21&0.217002&0.001752&17&17&14.8523\\
22&0.231000&0.001752&18&18&15.5716\\
23&0.244468&0.001752&19&19&16.2799\\
24&0.257427&0.001752&20&20&16.9782\\
25&0.269897&0.001752&21&21&17.6665\\
26&0.281899&0.001752&22&22&18.3454\\
27&0.293457&0.001752&23&23&19.0154\\
28&0.304592&0.001752&24&24&19.6769\\
29&0.315324&0.001752&25&25&20.3301\\
30&0.325674&0.001752&26&26&20.9755\\
31&0.335659&0.001752&27&27&21.6134\\
32&0.345300&0.001752&28&28&22.2440\\
33&0.354613&0.001752&29&29&22.8676\\
34&0.363614&0.001752&30&30&23.4845\\
35&0.372318&0.001752&31&31&24.0948\\
\bottomrule\end{tabular}\end{center}
\lead{Exact endpoint.} At $n=35$ the number of feasible derangements is\par\smallskip{\raggedright\scriptsize\ttfamily 1415312002\allowbreak 2482603530\allowbreak 9537025106\allowbreak 6130780514}.
\clearpage\subsection*{Target 4, orders 36 through 61}
The first probabilities use every derangement. Quantiles and mean are conditional on feasibility. The minimum budget column uses exactly $r$ deletions as a cap.
\begin{center}\renewcommand{\arraystretch}{0.94}\small\setlength{\tabcolsep}{5pt}\begin{tabular}{rrrrrr}\toprule
$n$&feasible&min. budget&median&90th&mean\\\midrule
36&0.380740&0.001752&32&32&24.6988\\
37&0.388895&0.001752&33&33&25.2968\\
38&0.396793&0.001752&34&34&25.8888\\
39&0.404448&0.001752&35&35&26.4752\\
40&0.411872&0.001752&36&36&27.0560\\
41&0.419074&0.001752&37&37&27.6315\\
42&0.426064&0.001752&38&38&28.2017\\
43&0.432853&0.001752&39&39&28.7669\\
44&0.439450&0.001752&40&40&29.3271\\
45&0.445862&0.001752&41&41&29.8825\\
46&0.452097&0.001752&42&42&30.4333\\
47&0.458164&0.001752&43&43&30.9796\\
48&0.464069&0.001752&44&44&31.5214\\
49&0.469819&0.001752&45&45&32.0589\\
50&0.475420&0.001752&46&46&32.5922\\
51&0.480878&0.001752&47&47&33.1213\\
52&0.486200&0.001752&48&48&33.6465\\
53&0.491390&0.001752&49&49&34.1678\\
54&0.496453&0.001752&50&50&34.6852\\
55&0.501394&0.001752&51&51&35.1989\\
56&0.506219&0.001752&36&52&35.7089\\
57&0.510931&0.001752&36&53&36.2153\\
58&0.515534&0.001752&36&54&36.7182\\
59&0.520032&0.001752&36&55&37.2177\\
60&0.524429&0.001752&36&56&37.7139\\
61&0.528729&0.001752&37&57&38.2067\\
\bottomrule\end{tabular}\end{center}
\lead{Exact endpoint.} At $n=61$ the number of feasible derangements is\par\smallskip{\raggedright\scriptsize\ttfamily 9872872876\allowbreak 3670013790\allowbreak 6409896971\allowbreak 2164689588\allowbreak 1492517381\allowbreak 4860003442\allowbreak 7665259603\allowbreak 7762654538\allowbreak 420}.
\clearpage\subsection*{Target 5, orders 10 through 35}
The first probabilities use every derangement. Quantiles and mean are conditional on feasibility. The minimum budget column uses exactly $r$ deletions as a cap.
\begin{center}\renewcommand{\arraystretch}{0.94}\small\setlength{\tabcolsep}{5pt}\begin{tabular}{rrrrrr}\toprule
$n$&feasible&min. budget&median&90th&mean\\\midrule
10&0.000708&0.000708&5&5&5.0000\\
11&0.002360&0.000000&6&6&6.0000\\
12&0.004975&0.000059&7&7&6.9763\\
13&0.008468&0.000236&8&8&7.9164\\
14&0.012718&0.000181&9&9&8.8502\\
15&0.017595&0.000161&10&10&9.7605\\
16&0.022982&0.000172&11&11&10.6541\\
17&0.028773&0.000173&12&12&11.5361\\
18&0.034879&0.000172&13&13&12.4064\\
19&0.041225&0.000172&14&14&13.2637\\
20&0.047748&0.000172&15&15&14.1100\\
21&0.054396&0.000172&16&16&14.9461\\
22&0.061126&0.000172&17&17&15.7728\\
23&0.067903&0.000172&18&18&16.5902\\
24&0.074699&0.000172&19&19&17.3989\\
25&0.081489&0.000172&20&20&18.1991\\
26&0.088256&0.000172&21&21&18.9914\\
27&0.094984&0.000172&22&22&19.7762\\
28&0.101659&0.000172&23&23&20.5536\\
29&0.108273&0.000172&24&24&21.3240\\
30&0.114817&0.000172&25&25&22.0877\\
31&0.121285&0.000172&26&26&22.8449\\
32&0.127672&0.000172&27&27&23.5957\\
33&0.133975&0.000172&28&28&24.3406\\
34&0.140190&0.000172&29&29&25.0795\\
35&0.146317&0.000172&30&30&25.8128\\
\bottomrule\end{tabular}\end{center}
\lead{Exact endpoint.} At $n=35$ the number of feasible derangements is\par\smallskip{\raggedright\scriptsize\ttfamily 5562007727\allowbreak 1461126636\allowbreak 0529666767\allowbreak 307100514}.
\clearpage\subsection*{Target 5, orders 36 through 61}
The first probabilities use every derangement. Quantiles and mean are conditional on feasibility. The minimum budget column uses exactly $r$ deletions as a cap.
\begin{center}\renewcommand{\arraystretch}{0.94}\small\setlength{\tabcolsep}{5pt}\begin{tabular}{rrrrrr}\toprule
$n$&feasible&min. budget&median&90th&mean\\\midrule
36&0.152353&0.000172&31&31&26.5406\\
37&0.158298&0.000172&32&32&27.2630\\
38&0.164151&0.000172&33&33&27.9803\\
39&0.169914&0.000172&34&34&28.6925\\
40&0.175586&0.000172&35&35&29.3998\\
41&0.181168&0.000172&36&36&30.1024\\
42&0.186661&0.000172&37&37&30.8003\\
43&0.192066&0.000172&38&38&31.4937\\
44&0.197384&0.000172&39&39&32.1828\\
45&0.202617&0.000172&40&40&32.8675\\
46&0.207765&0.000172&41&41&33.5480\\
47&0.212831&0.000172&42&42&34.2245\\
48&0.217816&0.000172&43&43&34.8969\\
49&0.222721&0.000172&44&44&35.5655\\
50&0.227548&0.000172&45&45&36.2302\\
51&0.232298&0.000172&46&46&36.8912\\
52&0.236974&0.000172&47&47&37.5485\\
53&0.241576&0.000172&48&48&38.2023\\
54&0.246106&0.000172&49&49&38.8526\\
55&0.250565&0.000172&50&50&39.4994\\
56&0.254956&0.000172&51&51&40.1429\\
57&0.259280&0.000172&52&52&40.7830\\
58&0.263537&0.000172&53&53&41.4200\\
59&0.267730&0.000172&54&54&42.0537\\
60&0.271860&0.000172&55&55&42.6844\\
61&0.275929&0.000172&56&56&43.3120\\
\bottomrule\end{tabular}\end{center}
\lead{Exact endpoint.} At $n=61$ the number of feasible derangements is\par\smallskip{\raggedright\scriptsize\ttfamily 5152373230\allowbreak 5390859037\allowbreak 2808722412\allowbreak 7624782449\allowbreak 7914846425\allowbreak 4874479759\allowbreak 7419555851\allowbreak 6866654538\allowbreak 420}.


\begin{thebibliography}{9}
\bibitem{at} R. Arratia and S. Tavar\'e. The cycle structure of random permutations. Annals of Probability 20 (1992), 1567--1591.
\end{thebibliography}
\end{document}